\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Christopher D. Long}]{hyperref}
\definecolor{sea}{HTML}{006461}
\definecolor{ink}{HTML}{18334A}
\definecolor{slate}{HTML}{516579}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\hypersetup{pdftitle={Stopping-time moments of Bernoulli factories}}

\title{Stopping-time moments of Bernoulli factories}
\author{Christopher D. Long}
\date{11 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We characterize the stopping-time moment budgets attainable by adaptive Bernoulli factories with free auxiliary randomness through inequalities on finitely many target values. For every positive order, we construct a continuous target satisfying the uniform local approximation sum of Conjecture D for which every factory has infinite moment on a residual set in an interior interval. The sum is necessary below order one. At and above order one, endpoint examples disprove necessity. We also separate pointwise and uniform moments and give an inverse theorem for summable uniform tails.
\end{abstract}

\section*{Introduction}
A Bernoulli factory reads independent bits of unknown bias $p$ and returns a bit of prescribed bias $f(p)$. The input length can depend on the values already seen. Holtz, Nazarov and Peres \cite{HNP} asked when this length has a finite moment of a specified order. There are two distinct issues. A single rule may have finite moment at every bias without a uniform bound. Even a uniform moment bound need not give a summable series of worst-case tails.

Our first result gives a dual characterization by finite tests (Theorem~\ref{thm:budget}). It permits adaptive stopping, in contrast to the advance choice of sample size in \cite{edge}. It does not give a characterization by intrinsic smoothness. Section~\ref{sec:moment-extra} examines the local approximation criterion proposed as Conjecture D in \cite{IV}. The exponent $\alpha$ is the order of the moment. For every allowed approximation degree $q$, the results on $[0,1]$ are as follows.
\begin{center}
\begin{tabular}{lcc}
\toprule
Order & Local condition necessary & Local condition sufficient\\
\midrule
$0<\alpha<1$ & Yes & No\\
$\alpha\ge1$ & No & No\\
\bottomrule
\end{tabular}
\end{center}
The failure of necessity uses an endpoint. The failure of sufficiency occurs strictly inside the interval. Its proof compares the costs of continuing to sample at several times and nearby biases. Conditioning on survival leaves most intervening blocks close enough to their original laws to force a large total cost. A tree of nested intervals then separates this cost from the local approximation sum.

\section{Finite moments from finite tests on the target}
\label{sec:dual}
A bias $p$ belongs to a specified nonempty set $D\subseteq[0,1]$. The target is $f:D\to[0,1]$. The output is a single bit of mean $f(p)$. We first allow independent randomness, and count the number $T$ of input tosses, including the possibility $T=0$. A decision tree may contain arbitrary real transition probabilities. This model allows arbitrary decision trees, without requiring a finite program. For background see \cite{NP,Occil}. The tests below use only values of $f$, products, sums and minima. The recursion does not use $f$ at all. It can be computed once for a family of targets.

\subsection{The test}
Fix $s>0$, an integer $N\ge1$, finitely many biases $p_1,\ldots,p_l\in D$, and three nonnegative vectors $u,v,w$ of length $l$. Put
\[
 L_{t,k}(a)=\sum_{i=1}^l a_i p_i^k(1-p_i)^{t-k},\qquad
 d_t=(t+1)^s-t^s,
\]
with $0^0=1$. Set $V_{N,k}=0$. In decreasing order $t=N-1,\ldots,0$, set
\[
 V_{t,k}=\min\left\{L_{t,k}(u),\ L_{t,k}(v),\
     d_t L_{t,k}(w)+V_{t+1,k}+V_{t+1,k+1}\right\}.
 \tag{1}
\]
There is no binomial factor in $L$ since it is the likelihood of a particular word. This takes $O(lN^2)$ arithmetic operations.

\begin{theorem}[Moment budgets]\label{thm:budget}
For any finite-valued $b:D\to[0,\infty)$, one exact randomized factory has $\mathbb E_p T^s\le b(p)$ for all $p\in D$ if and only if every such test satisfies
\[
 \boxed{\quad V_{0,0}\ \le\
 \sum_i \big[u_i f(p_i)+v_i(1-f(p_i))+w_i b(p_i)\big].\quad}       \tag{2}
\]
In particular the minimum uniform moment, with infinity allowed, is the functional
\[
 \mathcal M_s(f)=
 \sup_{\substack{N\ge1,\,p_i\in D,\,u,v,w\ge0\\ \sum w_i=1}}
 \left(V_{0,0}-\sum_i [u_i f(p_i)+v_i(1-f(p_i))]\right).
 \tag{3}
\]
If finite it is attained. For the pointwise question one may equivalently ask for an increasing cover $D=\bigcup_{j\ge1}D_j$ by relatively closed sets for which (2) holds on all finite lists with $b(p_i)$ replaced by any $j_i$ such that $p_i\in D_{j_i}$.
\end{theorem}
\begin{proof}
At depth $N$ leave surviving paths undecided. At every shorter word permit a decision of one, a decision of zero, or another input toss. For a finite rule let $A_i,B_i$ be its two decision probabilities strictly before this horizon and $C_i=\mathbb E_{p_i}\min(T,N)^s$, charging undecided paths $N^s$. A unit of mass continuing after $t$ tosses pays $d_t$. The minimum of $\sum_i(u_iA_i+v_iB_i+w_iC_i)$ is exactly (1) at the root, by conditioning on the current word. A tie can be broken arbitrarily. Randomization gives the convex hull of the finitely many pure rules.

We need $A_i\le f(p_i)$, $B_i\le1-f(p_i)$ and $C_i\le b(p_i)$. The achievable vectors plus the nonnegative orthant form a closed convex set, since the convex hull is compact. A point outside has a strictly separating lower support functional, which must have nonnegative weights because of the orthant. Hence (2) is exactly finite feasibility. Truncating any purported infinite rule proves necessity.

For sufficiency put a probability triple at every finite binary word, specifying its two decisions and continuation. In the truncated cost at horizon $N$, decision coordinates at depths $N$ and greater are ignored. A randomized finite rule is realized this way by conditioning on reaching the word, independently of $p$, since the auxiliary tape sees the same fixed word. The countable product of these compact triangles is compact. Each truncated constraint is closed and depends on finitely many coordinates. Any finite set of constraints is satisfied by the finite solution for the union of its biases and its largest horizon, by monotonicity in the horizon. Compactness gives one rule satisfying every constraint. Monotone convergence gives the moment bounds and hence almost sure termination. The two limiting decision probabilities sum to one, forcing equality in both target bounds.

For (3), $w=0$ is automatic since the rule can wait until the horizon. Otherwise normalize by $\sum w_i$. The supremum is nonnegative by $u=v=0$. For pointwise finiteness use the sublevel sets of the actual moment, relatively closed because it is a supremum of continuous truncated costs. In the other direction use the least covering index as budget.
\end{proof}

When $D$ is an interval and $f$ is continuous, rational vectors and biases in a countable dense subset suffice in (3) by continuity of each test. Thus for rational $s$ and rational data there are exact algebraic certificates for every strict violation of a uniform budget. This is a characterization by inequalities on target values. It need not yield a terminating membership algorithm. The same recursion works for any increasing unbounded cost of depth vanishing at zero by replacing $d_t$ by its successive differences.

\paragraph{Counting fair tosses or forbidding them.}
Finiteness of moments in either sense is unchanged if one input toss and one fair toss are charged per round, starting at round one. Indeed at level $n$ group the words by input head count $k$. Multiply each conditional decision probability given the type (cumulative through $n$) by $2^n\binom nk$ and round down. Inherited counts are twice the sum of the two parent counts, so nesting survives. The added tail is at most $2^{1-n}\sum_k p^k(1-p)^{n-k}\le2^{1-n}$. Here the sum without binomial coefficients is bounded by the binomial expansion of one. The same rounding without $2^n$ proves equivalence for input-only trees on the open interval pointwise, and uniformly on a compact interior interval, since the added tail is at most $2(n+1)\max(p,1-p)^n$. Exact costs in (3) are for free independent randomness. At deterministic endpoints the input-only model has extra restrictions.

\subsection{One closed-interval target separates every positive order}
\begin{proposition}
There is a continuous $f:[0,1]\to[1/2,3/4]$ for which one factory has all moments finite pointwise, yet no factory has a uniformly bounded positive moment, even on $[1/3,2/3]$.
\end{proposition}
\begin{proof}
For $j\ge3$ take $z_j=1/2+2^{-j}$, $a_j=2^{-j^2}$, $m_j=2^{4j}$ and $n_j=2^{j^4}$. Write $G_j(p)$ for the chance a binomial fraction of size $m_j$ is within $2^{-j-2}$ of $z_j$, and $H_j(p)$ for the chance an independent fraction of size $n_j$ is at least $z_j$. Put
\[
 f(p)=1/2+\tfrac14\sum_{j\ge3} a_j G_j(p)H_j(p).
\]
The series converges uniformly. Choose the constant-one branch with probability $1/2$, branch $j$ with probability $a_j/4$, and zero otherwise. On branch $j$, test the first event and proceed to the second test only after it succeeds. We have $\sum a_j m_j^s<\infty$ for every $s>0$. At each fixed $p$, including $1/2$, for sufficiently large $j$ the distance from $p$ to the gate interval is at least $2^{-j-1}$. Thus $G_j(p)\le2\exp(-2^{2j-1})$ eventually, enough for every moment of the second cost.

For $x_j^\pm=z_j\pm 2/\sqrt{n_j}$, the $j$th threshold probability rises by at least $7/8$ by Chebyshev's inequality, and $G_j(x_j^+)\to1$. Every threshold is nondecreasing. The gate probabilities are Lipschitz with constants $m_j$ by coupling the tosses. Hence
\[
 4(f(x_j^+)-f(x_j^-))\ge \tfrac12 a_j
       -(x_j^+-x_j^-)\sum_i a_i m_i
\]
for large $j$. This excludes every positive H\"older order on the stated interval. But a uniform $s$-moment bound $M$ implies such an order. Couple bias $p$ to $q>p$ by changing zeros to ones independently with probability $(q-p)/(1-p)$ while sharing the auxiliary randomness. Conditional on the entire $p$ run, the outputs agree if no change occurred by its stopping time. With $a=\min(1,s)$ we obtain
\[
 |f(q)-f(p)|\le \mathbb E_p\min(1,T(q-p)/(1-p))
       \le M^{a/s}((q-p)/(1-p))^a .
\]
This is the required contradiction.
\end{proof}

\section{Pointwise moment obstructions and the local approximation conjecture}
\label{sec:moment-extra}

Let $T$ count input tosses and put $R_n(p)=\Pr_p(T>n)$, allowing independent randomness. The arguments also work when one input toss and one fair toss are charged per round. Real-valued decisions in the constructions below can be performed by comparing independent binary digits to a fixed threshold. Alternatively one can round the cumulative acceptance and rejection counts down separately at every time $n$ in the paired-toss model. Indeed, a type $k$ has $2^n\binom nk$ equiprobable words. Counts inherited from its two parents are doubled and added, so the floors preserve nesting. The extra tail is at most $2^{1-n}$.

We address the further questions of \cite{IV}, in particular Conjecture D. Unless specified otherwise, scale indices in sums below range over $1,2,4,\ldots$. For $\alpha>0$ the dyadic identity up to constants is
\[
 \mathbb E_p(1+T)^\alpha \asymp_\alpha 1+\sum_n n^\alpha R_n(p).
\]
This follows by summing the geometric series for the dyadic $n<T$ path by path.

\subsection{Finite cost at a single bias constrains nearby approximation}

For $q$ a nonnegative integer, denote uniform approximation by algebraic polynomials of degree at most $q$ on an interval $I$ by $E_q(f;I)$.
Write $\Delta_n(p)=\max\{n^{-1},\sqrt{p(1-p)/n}\}$.

\begin{theorem}\label{thm:local-moment}
Suppose $\mathbb E_p T^\alpha<\infty$ at a single point $0<p<1$ and the factory is exact on a neighborhood of that point. Let $q+1>2\alpha$ and $H>0$. Then
\[
 \sum_{n\ {\rm dyadic}} n^\alpha E_q(f;[p-H\Delta_n(p),p+H\Delta_n(p)])<\infty
\]
with any finitely many terms omitted to keep the intervals in the neighborhood. In particular, for every positive noninteger $\alpha$ and any $c\ne0$, a target equal near $p$ to $1/2+c|x-p|^{2\alpha}$ has infinite $\alpha$-moment at $p$ for every exact factory.
\end{theorem}
\begin{proof}
Fix $A>8(1+H)$ and write $M_n=\sup\{R_n(y): |y-p|\le A\Delta_n(p),\,0\le y\le1\}$. Each $R_n$ is a Bernstein polynomial with nonnegative coefficients. Cauchy--Schwarz on the input likelihood ratio, applied to the event $T>n$, gives
\[
 R_n(y)\le \left(1+\frac{(y-p)^2}{p(1-p)}\right)^{n/2}
             \sqrt{R_n(p)R_n(z)},\qquad
 z=\frac{y^2/p}{1+(y-p)^2/[p(1-p)]}.
\]
Indeed the square of the likelihood ratio, times the $p$-law, equals the $z$-law times the displayed normalizing factor squared. For large $n$, $|z-p|\le3|y-p|$ and $\Delta_{n/16}(p)\ge4\Delta_n(p)$. Monotonicity in time therefore gives
\[
 n^\alpha M_n \le C_{A,\alpha} n^\alpha R_n(p)
                   +\tfrac12 (n/16)^\alpha M_{n/16}
\]
by the arithmetic--geometric mean inequality. Summing to a finite cutoff and absorbing the shifted sum proves $\sum_n n^\alpha M_n<\infty$.

Let $P_m(y)$ be the probability of output one and $m/2<T\le m$ for dyadic $m\ge2$. It has nonnegative degree-$m$ Bernstein coefficients and $P_m\le R_{m/2}$. With $s=|z|+|1-z|$ we have
\[
 |P_m(z)|\le s^m P_m(|z|/s).
\]
On the circle $|z-p|=2(1+H)\Delta_m(p)$, for large $m$, $s=1+O_{p,H}(1/m)$ by Taylor expansion and $\big||z|/s-p\big|\le 2|z-p|$. Hence $|P_m(z)|\le C_{p,H}M_{m/2}$. By Cauchy's estimate, truncating the Taylor series at $q$ on the interval for $n\ge m$ costs at most
\[
 C_{p,H,q} (m/n)^{(q+1)/2} M_{m/2}.
\]
The finite initial block, including outputs by time one, contributes $O_{p,H,q}(n^{-(q+1)/2})$. Uncounted outputs after time $n$ contribute at most $M_n$. Summing with weights $n^\alpha$ gives the assertion by a geometric series. For the cusp, rescaling the interval to $[-1,1]$ gives error exactly $|c|(H\Delta_n(p))^{2\alpha}E_q(|t|^{2\alpha};[-1,1])$. The final factor is positive since $2\alpha$ is not an even integer. Thus the terms do not tend to zero.
\end{proof}

In particular the cusp obstruction in Proposition C of \cite{IV} extends to all nonintegral $\alpha>0$ and requires no uniform tail assumption. The final subsection gives an independent separation by global approximation order. For an integer $\alpha$ the cusp displayed here is a polynomial and has no such obstruction.

\subsection{Endpoint failure of Conjecture D}

The conjecture asks whether uniform finiteness of the moment is equivalent to
\[
 \sup_{p\in[0,1]}\sum_n n^\alpha
 \inf_{Q\in\Pi_q}\sup_{x\in[0,1]}
 \frac{|f(x)-Q(x)|}{(1+|x-p|/\Delta_n(p))^{2q+2}}<\infty ,
 \qquad q+1>2\alpha.
\]
Here $q\ge1$ is an integer and $\Pi_q$ is the space of polynomials of degree at most $q$. We denote the infimum at scale $n$ by $e_n(f;p)$. The model of \cite{IV} charges one input and one fair toss per round. Section~\ref{sec:dual} shows why the finiteness tests transfer to that model.

\begin{theorem}\label{thm:failure-D}
For every $\alpha\ge1$, the indicated condition fails for some continuous $f:[0,1]\to[1/2,3/4]$ admitting a factory with $\sup_p\mathbb E_p T^\alpha<\infty$.
\end{theorem}
\begin{proof}
The examples use $f=1/2+g/4$. Choose between constant one, running the $g$-factory, and constant zero with probabilities $1/2,1/4,1/4$.

For $\alpha=d+\beta$, $d\ge1$ integral and $0<\beta<1$, set $g(p)=p^\alpha$. Require $d$ consecutive heads. On passing this test, simulate $p^\beta$ by testing for at least one head among $K$ further tosses, stopping at the first head. The independent integer $K$ has generating function $1-(1-z)^\beta$. This is the fractional-power construction of \cite{Mendo} written with a random cutoff. Its coefficients are positive and sum to one by the binomial series. Its tail is $\Pr(K>n)=\prod_{j=1}^n(1-\beta/j)\le(n+1)^{-\beta}$. Thus $\Pr_p(T>d+n)\le p^d(1-p)^n(n+1)^{-\beta}$. The moment contribution beyond the initial tests is bounded by a constant times
\[
 p^d \sum_{n=0}^\infty (n+1)^{d-1}(1-p)^n\le (d-1)!,
\]
using $(n+1)^{d-1}\le (d-1)!\binom{n+d-1}{d-1}$. At $p=0$ the initial test fails immediately. On $[0,1/n]$ the best error for $g$ is $n^{-\alpha} E_q(t^\alpha;[0,1])$, so the sum at zero diverges.

For integer $\alpha=d\ge1$, require $d$ initial heads and then wait for the first further head, at time $K$ counted after the gate. Output one if
\[
 K\in S=\bigcup_{j\ge0}[4^j,2\cdot4^j)\cap\mathbb N .
\]
Set $g(0)=0$ and $g(p)=p^{d+1}\sum_{k\in S}(1-p)^{k-1}$ for $p>0$. This function is continuous, since $0\le g(p)\le p^d$ and the series converges locally uniformly away from zero. The identical tail argument with $\beta=0$ gives the uniform bound.

Take $n=4^\ell$. For $t>0$ fixed, Riemann sums give
\[
 n^d g(t/n)\longrightarrow F(t)=t^{d+1}\int_U e^{-tu}\,du,\qquad
 U=\bigcup_{j\in\mathbb Z}[4^j,2\cdot4^j).
\]
Truncation to $[\eta,M]$ leaves errors $O_t(\eta+1/n+e^{-tM})$ by geometric summation. The function $F$ is analytic for $t>0$ and $F(4t)=4^d F(t)$. It cannot agree with a polynomial on $(0,1)$, since that would force $F(t)=ct^d$ on $(0,\infty)$ and hence $\mathbf1_U=c$ almost everywhere by uniqueness of the Laplace transform. The latter uniqueness also follows by substituting $v=e^{-u}$ at all positive integer $t$ and using density of polynomials in $C[0,1]$.

If the rescaled errors $n^d E_q(g;[0,1/n])$ had a subsequence tending to zero, the corresponding rescaled polynomials would converge to $F$ pointwise on $(0,1]$. Convergence at $q+1$ distinct points gives convergence of coefficients, a contradiction. The weight in the conjecture at $p=0$ is at least $2^{-2q-2}$ throughout $[0,1/n]$. Both examples therefore violate the conjectured necessity.
\end{proof}

\subsection{Summing the uniform tails}

The following implication answers question 4 of \cite{IV}. Compare the power-law estimates of Taylor \cite{Taylor}.

\begin{proposition}
For a factory exact on $[0,1]$, take both series in this statement over all positive integers. If $\sum_{n\ge1} n^{\alpha-1}\sup_p R_n(p)<\infty$, then $\sum_{k\ge1} k^{2\alpha-1}E_k(f;[0,1])<\infty$. The converse for continuous targets strictly between zero and one follows from the explicit tail estimate in Theorem A of \cite{IV}.
\end{proposition}
\begin{proof}
For the same dyadic blocks $P_m$, set $B_m=\sup_{[0,1]}R_{m/2}$ and $G_m(\theta)=P_m((1+\cos\theta)/2)$. In the strip $|\Im\theta|\le m^{-1/2}$, the argument $z=(1+\cos\theta)/2$ satisfies $|z|+|1-z|=\cosh(\Im\theta)$ by the half-angle identities. Thus $|G_m(\theta)|\le e^{1/2}B_m$, and on the real axis $\|G_m^{(s)}\|_\infty\le s!e^{1/2}m^{s/2} B_m$. The classical periodic Jackson inequality \cite{DL} at integer order $s>2\alpha$, followed by symmetrization of the approximant to make it even, gives
\[
 E_k(P_m;[0,1])\le C_s B_m\min\{1,(\sqrt m/k)^s\}.
\]
Indeed every even trigonometric polynomial of degree $k$ is algebraic of degree at most $k$ in $(1+\cos\theta)/2$. The acceptance block through time one is affine. The dyadic blocks sum uniformly by the hypothesis and monotonicity of the tails. Subadditivity, followed by summation over dyadic $k$ split at $\sqrt m$, yields
\[
 \sum_{k\ {\rm dyadic}} k^{2\alpha}E_k(f;[0,1])
 \le C_{s,\alpha}\sum_{m\ {\rm dyadic},\,m\ge2}m^\alpha B_m<\infty.
\]
Dyadic condensation on both sides is valid by monotonicity of the respective unweighted sequences.
\end{proof}

\subsection{Where the local approximation condition is necessary}
Continue to use $q+1>2\alpha$ and now suppose the domain is $[0,1]$.
Let $e_n(f;p)$ denote the weighted infimum in Conjecture D and put $v=p(1-p)$.
\begin{proposition}\label{prop:D2-correct}
If $\sup_p\mathbb E_p(1+T)^\alpha=K<\infty$, then
\[
 \sup_{0<p<1}\sum_{n:\,nv\ge1}n^\alpha e_n(f;p)
   \le C_{q,\alpha}K .
\]
If $0<\alpha<1$, the bound holds with the sum over all dyadic $n$ and the supremum over the whole closed interval.
\end{proposition}
\begin{proof}
Use $H=1$ and $A=32$ in the proof of Theorem~\ref{thm:local-moment}. Once $nv\ge C_A$ the same likelihood bound is uniform. Indeed, for $h=y-p$ the shifted parameter satisfies
\[
 z-p=\frac{2h+(1-2p)h^2/v}{1+h^2/v},
\]
and $|h|\le v$ if $C_A\ge A^2$. For $1\le nv<C_A$ there are boundedly many dyadic terms and $n^\alpha M_n\le K$ by Markov. Absorption thus gives $\sum_{nv\ge1} n^\alpha M_n\le C_\alpha K$.

When $nv<1$ and $p\le1/2$, the relevant $y$ satisfy $y\le (A+2)/n$. Split according to the first head. Before that head the input is the deterministic zero path, giving
\[
 R_n(y)\le R_n(0)+\frac{A+2}{n}\sum_{i=0}^{n-1}R_i(0).
\]
If $\alpha<1$, summing this bound with the weights $n^\alpha$ costs $O_\alpha(K)$ because $\sum_{n>i,\,n\ {\rm dyadic}} n^{\alpha-1}\le C_\alpha(i+1)^{\alpha-1}$. Reflect at $1$ to handle $p>1/2$.

The complex-circle estimates used in Theorem~\ref{thm:local-moment} also hold uniformly at all scales on $|z-p|=4\Delta_m(p)$. For $mv<64$ use $s\le1+2|z-p|\le1+64/m$. Otherwise $|z-p|\le v/2$ and $s\le1+|z-p|^2/v$, by expansion of the two moduli about their positive real parts. Since $\Delta_m/\Delta_n\ge\sqrt{n/m}$ for $m\le n$, we obtain at every $p$ and $n$ the estimate for $b_n=E_q(f;[p-\Delta_n,p+\Delta_n]\cap[0,1])$
\[
 b_n\le M_n+C_q n^{-(q+1)/2}
       +C_q\sum_{2\le m\le n}(m/n)^{(q+1)/2} M_{m/2}.
\]
For $\alpha<1$ we can therefore sum all terms as before. For arbitrary $\alpha$ sum only over $nv\ge1$. For $mv<2$, put $\gamma=(q+1)/2-\alpha>0$. Markov's inequality bounds the weighted double sum by
\[
 C K\sum_{nv\ge1}\sum_{m\le n,\,mv<2}(m/n)^\gamma
 \le C' K\sum_{nv\ge1}(nv)^{-\gamma}\le C'' K .
\] The bound for $b_n$ and Markov's inequality also give $\sup_{p,n}n^\alpha b_n\le C_{q,\alpha} K$.

Finally, choose a best local polynomial $Q_m$ for each $b_m$. On the interval for $2m$, $\|Q_m-Q_{2m}\|\le2b_m$. By rescaling that interval and using equivalence of norms on $\Pi_q$,
\[
 |Q_m(x)-Q_{2m}(x)|\le C_q b_m(1+|x-p|/\Delta_m)^q
 \quad (0\le x\le1).
\]
For a fixed $x$, start at the largest dyadic $j\le n$ with $|x-p|\le\Delta_j$ and telescope to $Q_n$. For each difference indexed by $m$ with $j\le m<n$, $|x-p|>\Delta_{2m}\ge\Delta_m/2$. Dividing by the weight denominator and using $\Delta_m/\Delta_n\ge\sqrt{n/m}$ gives
\[
 e_n(f;p)\le C_q \sum_{m\le n}(m/n)^{q+1} b_m.
\]
The initial error $b_j$ obeys the same bound, including $j=n$. Geometric summation, using the individual bound on $m^\alpha b_m$ for excluded coarse levels, proves the claim.
\end{proof}

In the notation of \cite{IV}, $B_m u$ denotes the mean of $u$ at a binomial fraction of size $m$. The auxiliary inverse estimate D2, if interpreted as using only gaps at times at or beyond $n$, cannot hold literally. A factory for $1/2+x^{q+1}/4$ can stop by $\max(2,q+1)$ paired rounds, yet its local degree-$q$ errors stay strictly positive. The preceding inverse estimate includes contributions from earlier scales.

\subsection{A short obstruction to the proposed barrier lemma D1}

The auxiliary statement D1 in the same manuscript asks for a construction valid for arbitrary nonnegative $u_m$ satisfying a local ratio bound. It fails for every $\alpha>0$ if $M>2\alpha$ and $M\ge1$. This obstruction alone would not decide sufficiency for actual approximation errors.

Let $p_*=1/2$, $n_j=16^{j+2}$, $y_j=p_*+n_j^{-1/2}$ and
$m_j=n_j2^{\lceil(\log_2 j)/\alpha\rceil}$, $j\ge1$. Put
\[
 u_{m_j}(x)=m_j^{-\alpha}(1+\sqrt{m_j}|x-y_j|)^{-M}
\]
and set all other $u_m$ to zero. The triangle inequality and $\Delta_m(x)\le m^{-1/2}$ give the required ratio bound
$u_m(y)\le u_m(x)(1+|x-y|/\Delta_m(x))^M$.
The intervals of radius $(y_j-p_*)/3$ about $y_j$ are disjoint. Outside its interval the weighted contribution $m_j^\alpha u_{m_j}(x)$ is $O(j^{-M/(2\alpha)})$, so the supremum of the weighted sum is finite.

We omit finitely many initial indices if needed so all displayed times are in the dyadic progression of \cite{IV}. D1 asks for $\Phi_m\ge u_m$ with the degree-$2m$ elevation of the values of $\Phi_m$ dominating the values of $\Phi_{2m}+u_m$ on the finer grid, and with the weighted Bernstein sums controlled by the weighted sums of $u_m$. If D1 held, $R_m=B_m\Phi_m$ would be decreasing in $m$ by its elevation requirement, have nonnegative coefficients, dominate $B_m u_m$ and have finite weighted sum uniformly in $x$. In particular
\[
 R_{n_j}(y_j)\ge R_{m_j}(y_j)\ge c_M m_j^{-\alpha},
\]
by Chebyshev's inequality for the binomial fraction within $1/\sqrt{m_j}$ of its mean. The likelihood and absorption argument of Theorem~\ref{thm:local-moment} uses only nonnegative Bernstein coefficients and decrease (apply Cauchy--Schwarz with the coefficients as weights), so it applies to these $R_m$ as well. At $p_*$ it forces $\sum_j n_j^\alpha R_{n_j}(y_j)<\infty$, contrary to $\sum_j(n_j/m_j)^\alpha=\infty$.

\subsection{Why local summability alone does not suffice}

The next construction concerns the converse direction of Conjecture D. It takes place strictly inside the bias interval. The source of the obstruction is the cost of keeping the algorithm running at several nearby biases and several different times.

\begin{theorem}\label{thm:treeD}
For any $\alpha>0$ and integer $q\ge1$ with $q+1>2\alpha$, there is a continuous $f:[0,1]\to[1/2,3/4]$, equal to $1/2$ off $[1/3,2/3]$, such that
\[
 \sup_p\sum_{n\ {\rm dyadic}} n^\alpha e_n(f;p)<\infty,
 \qquad
 \sup_p \mathbb E_p T^\alpha=\infty
\]
for every exact factory. Here $e_n$ is the weighted approximation error in Conjecture D.
\end{theorem}

\paragraph{Parameters of one bump.}
Fix a nonzero smooth function $\psi$ supported in $(-1,1)$ with $0\le\psi\le1$. For large $L$ a power of two put
\[
 D=\tfrac18\sqrt{\log L},\quad r=L^2,\quad
 n_j=n_0 r^j\quad(0\le j\le L),\quad
 N=r n_L,\quad w=N^{-1/2},\quad A=w^{2\alpha}.
\]
Take $n_0$ a power of two as large as needed, always $n_0\ge L^2$. Center the bump $b(x)=A\psi((x-z)/w)$ at $z\in(1/3,2/3)$. In the coordinate $\theta(x)=\log(x/(1-x))$ make two disjoint closed witness intervals $J_j^\pm$ for each $j$. Their centers and radii in that coordinate are
\[
\begin{array}{c|cc}
 j & \text{center} & \text{radius}\\ \hline
 0 & \theta(z)\pm n_0^{-1/2}&1/(4\sqrt{n_0})\\
 1,\ldots,L & \theta(z)\pm D/\sqrt{n_j}&1/(4D\sqrt{n_j}).
\end{array}
\]
For sufficiently large $L$ all the intervals are pairwise disjoint and avoid $[z-w,z+w]$, since $D/L$ tends to zero. We keep them in $(1/3,2/3)$ by increasing $n_0$.

\begin{lemma}\label{lem:multitest}
Suppose a target equals $1/2+b$ on $[z-w,z+w]$. If an exact factory has $\sup_p\mathbb E_p(1+T)^\alpha\le K<\infty$, then for all sufficiently large $L$ depending on $K,\alpha,q,\psi$, and \emph{any} choices $p_j^\pm\in J_j^\pm$,
\[
 \sum_{j=0}^L \big(R_{n_j}(p_j^+)+R_{n_j}(p_j^-)\big)\ \ge\ c L A
\]
with $c>0$ independent of $K,L,n_0,z$.
\end{lemma}
\begin{proof}
The probability $P$ of acceptance by $n_L$ is approximated on $[z-w,z+w]$ by a polynomial of degree $q$ with error at most
\[
 C_{q,\alpha} K w^{q+1} n_L^{(q+1)/2-\alpha}
     = C_{q,\alpha} K A r^{-((q+1)/2-\alpha)}.
\]
Indeed, apply the complex-circle bound of Theorem~\ref{thm:local-moment} to each dyadic acceptance block at $m\le n_L$, using $M_{m/2}\le K(m/2)^{-\alpha}$, and sum the Taylor remainders. The constants are uniform on the prescribed interior interval. The best local error of the target itself is $A E_q(\psi;[-1,1])>0$. Since $0\le f-P\le R_{n_L}$, there is $u\in[z-w,z+w]$ with $R_{n_L}(u)\ge c_0 A$ for some fixed $c_0>0$.

If either initial witness has $R_{n_0}(p_0^\pm)\ge LA$ we are done. Otherwise $R_{n_0}(u)\le C LA$. To see this, the function
\[
 \theta\longmapsto e^{n_0 B(\theta)}R_{n_0}(B'(\theta)),
 \qquad B(\theta)=\log(1+e^\theta),
\]
is a sum of nonnegative multiples of exponentials and hence log-convex. Interpolate between the two initial witnesses, which bracket $\theta(u)$, and use $B''\le1/4$ on an interval of length at most $3/\sqrt{n_0}$.

Under bias $u$, let $Q$ be the law of all auxiliary randomness and the first $n_L$ inputs given $T>n_L$, and $P_0$ their law given $T>n_0$. Their relative entropy is
\[
 D_{\rm KL}(Q\|P_0)=\log(R_{n_0}(u)/R_{n_L}(u))\le \log(C L/c_0).
\]
Under $P_0$, the successive fresh blocks from $n_{j-1}+1$ to $n_j$ are independent Bernoulli inputs of bias $u$, independent also of the initial history and auxiliary tape. Let $\eta_j$ be the $Q$-mean of the relative entropy of the conditional law of block $j$ given this past against the fresh product law. One can take the auxiliary tape here to be just the random finite table of actions through $n_L$, sampled independently of the inputs in advance. Thus the entropy calculation uses only finite spaces. The initial history includes this table. The chain rule for relative entropy \cite{CT}, with natural logarithms, gives $\sum_{j=1}^L\eta_j\le\log(C L/c_0)$.

Write $S_j=\sum_{i=1}^{n_j}(X_i-u)$, $v=u(1-u)$, and let $\Lambda_j^\pm$ be the input likelihood ratio of $p_j^\pm$ against $u$ through $n_j$. For $j\ge1$, $\lambda_\pm=\theta(p_j^\pm)-\theta(u)$ differs from $\pm D/\sqrt{n_j}$ by at most $1/(D\sqrt{n_j})$, since $w\sqrt{n_L}=1/L$. Thus
\[
 \log\Lambda_j^\pm=\lambda_\pm S_j
     -n_j\big(B(\theta(u)+\lambda_\pm)-B(\theta(u))-u\lambda_\pm\big).
\]
Taylor's formula bounds the second term in absolute value by $vD^2/2+C$ because $n_0\ge L^2$. Take the sign matching $S_j$, set $a=D-1/D$, and take $\sigma_j$ equal to the sign of $S_{j-1}$, choosing $+1$ at zero. Then
\[
 \Lambda_j^++\Lambda_j^-
 \ \ge\ c_1\exp\!\left(\frac{a|S_j|}{\sqrt{n_j}}-\frac{vD^2}{2}\right)
 \ \ge\ c_1 Y_j,\qquad
 Y_j=\exp\!\left(\frac{a\sigma_j(S_j-S_{j-1})}{\sqrt{n_j}}-\frac{vD^2}{2}\right).
\]
For either past-dependent sign, under the fresh product law
\[
 \log \mathbb E(Y_j\mid{\rm past})
   =\tfrac12v\big((1-1/r)a^2-D^2\big)+O(D^3/\sqrt{n_j})\ge-C_2,
 \qquad
 \mathbb E(Y_j^2\mid{\rm past})\le e^{2D^2}.
\]
For the first estimate, expand $B$ at the signed increment $a\sigma_j/\sqrt{n_j}$ and use $D^2-a^2=2-D^{-2}$ and $D^2/r=o(1)$. For the second, each centered bit has log moment generating function at most $t^2/8$ at $t$ by $B''\le1/4$. Apply this with $t=2a\sigma_j/\sqrt{n_j}$ to each of the $n_j-n_{j-1}$ bits. Truncation at $L^{1/4}$ loses at most $e^{2D^2}L^{-1/4}=o(1)$ in expectation. For the truncated variable, which lies in $[0,L^{1/4}]$, the loss on replacing the fresh law by the conditional law under $Q$ is at most $L^{1/4}$ times their total variation distance. Pinsker's inequality, averaging over the past under $Q$, and then Cauchy--Schwarz yield
\[
 \sum_{j=1}^L\mathbb E_Q Y_j
 \ge c_2 L-L^{1/4}\sqrt{L\sum_{j=1}^L\eta_j/2}\ge c_3 L .
\]
Finally $R_{n_j}(p_j^\pm)=\mathbb E_u[\mathbf1_{\{T>n_j\}}\Lambda_j^\pm]\ge R_{n_L}(u)\mathbb E_Q\Lambda_j^\pm$. Summing proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:treeD}]
For one bump the local approximation charge satisfies
\[
 \sum_{n\ {\rm dyadic}} n^\alpha e_n(b;p)
 \le C\min\{1,A|p-z|^{-2\alpha}\}.
 \tag{*}
\]
Indeed $e_n\le A$ and Taylor approximation at $p$ gives
$e_n\le C A(w\sqrt n)^{-(q+1)}$ since $\Delta_n\le n^{-1/2}$. Split the sum at $w^{-2}$. For $|p-z|\ge2w$ use the zero polynomial and $e_n\le C A(1+\sqrt n|p-z|)^{-(2q+2)}$ instead, splitting at $|p-z|^{-2}$.

For each large $L$ construct a finite tree inside an interval $I$ strictly inside $(1/3,2/3)$. Each active node has a host interval, starts with a bump at its midpoint, and has the $2(L+1)$ witness intervals as child hosts. Each edge to a child of index $j$ carries charge
\[
 b_0'=A n_0^\alpha,\qquad b_j'= A n_j^\alpha D^{-2\alpha}\quad(1\le j\le L).
\]
These charges depend only on $L,j$, since $A n_j^\alpha=r^{-(L+1-j)\alpha}$. A child is terminal, with no bump, as soon as the total edge charge along its path reaches one. The tree is finite because every edge costs at least a positive number for each fixed $L$. On the whole child interval the parent bump contributes at most $C b_j'$ by $(*)$.

Take all bumps and children in the concentric half of their host, and take all times in a child strictly larger than the parent's $n_L$. Increasing each local $n_0$ enforces these conditions without changing the edge charges. We can also require
\[
 \sum_{\text{all active nodes}} A_{\rm node}\,|I_{\rm node}|^{-2\alpha}<1,
\]
where $I_{\rm node}$ is the host and the sum includes all trees for an unbounded sequence of $L$ in pairwise disjoint root intervals. Indeed, enumerate nodes with parents first, allot summable positive budgets, and choose $n_0$ after the host is fixed. Require also $A\le1/4$. Set $f=1/2+\sum b$ over all nodes. Supports are disjoint, the series converges uniformly, and each central interval sees its own bump alone. For any $p$, a host $I_{\rm node}$ excluding $p$ has $|p-z|\ge |I_{\rm node}|/2$. Thus all nodes with $p$ outside their hosts contribute a bounded total by $(*)$ and the last summability requirement. Hosts containing $p$ form a path. Their charges sum to at most one plus the maximum edge charge and the last node contributes at most a constant. Subadditivity of $e_n$ now proves the claimed uniform local condition.

Suppose a factory with bound $K$ existed. Choose a tree with $L$ large enough for Lemma~\ref{lem:multitest}. Starting at its root, draw each child of index $j$ and specified sign with probability $n_j^{-\alpha}/Z$ where $Z=2\sum_{j=0}^L n_j^{-\alpha}$. Continue to a terminal host and take $p$ to be its midpoint. Given an active node, the conditional expected contribution $n_j^\alpha R_{n_j}(p)$ of its chosen edge is at least $c LA/Z$, by the lemma applied to arbitrary representatives of the child intervals and then averaged. More explicitly, sample a terminal descendant separately under each child using its conditional law. The lemma holds for every such tuple. Averaging and then choosing the edge cancels the factor $n_j^\alpha$ against its selection probability. The conditional expected edge charge is
\[
 2A(1+L D^{-2\alpha})/Z.
\]
The ratio of the expected moment contribution to the expected charge is at least $c' D^{2\alpha}$ for large $L$. Multiply each conditional inequality by the probability of reaching that node and sum over the finite tree. The expected sum of the selected moment terms is therefore at least $c'D^{2\alpha}$ because every path incurs charge at least one. But all selected times on any path are distinct dyadic times. The dyadic moment identity bounds their sum by $C_\alpha K$ for every terminal $p$. Sending $L$ to infinity yields a contradiction.
\end{proof}

\begin{proposition}\label{prop:pointwiseD}
The example can be strengthened so that every exact factory has infinite $\alpha$-moment on a residual set of biases in $[1/3,2/3]$, while the same uniform local approximation bound holds.
\end{proposition}
\begin{proof}
Enumerate a countable interval basis in $(1/3,2/3)$, repeating each interval infinitely often. In the $i$th interval place a finite tree as above and multiply all its bumps by $a_i=2^{-i}$, $i\ge1$. Trees may now overlap. Keep the unscaled charges and terminal rule within each tree, and the unscaled bound $\sum A_{\rm node}|I_{\rm node}|^{-2\alpha}\le1$ separately in each. Thus each unscaled tree has uniformly bounded local approximation sum. The scaled sum added to $1/2$ converges uniformly and retains the required bound and range by $\sum_i a_i=1$.

Set $\gamma=(q+1)/2-\alpha>0$ and choose $L_i$ large enough that
\[
 a_i D_i^{2\alpha}\longrightarrow\infty,\qquad
 r_i^{-\gamma}/a_i\longrightarrow0,
\]
where $r_i=L_i^2$ and $D_i=\sqrt{\log L_i}/8$. Put $c_\psi=E_q(\psi;[-1,1])>0$. In each central interval enforce the following two additional bounds by the freedom to increase $n_0$.
\begin{enumerate}
\item The finite sum of all preceding trees, a smooth function, has local degree-$q$ approximation error at most $c_\psi a_i A/4$. This is possible by Taylor's theorem and $w^{q+1}=o(A)$.
\item The sum of all later scaled trees has supremum norm at most $c_\psi a_i A/4$. For each previous node require the $k$th scaled tree, $k>i$, to have norm at most $2^{i-k} c_\psi a_i A/4$ for that node. At step $k$ there are only finitely many such requirements.
\end{enumerate}
Hence the full target has local best error at least $c_\psi a_i A/2$ on this node's central interval.

Suppose a factory has bounded moment on a nonempty open subinterval $V$ of $(1/3,2/3)$. Take infinitely many trees inside a fixed basis interval whose closure lies in $V$. The first Taylor estimate of Lemma~\ref{lem:multitest} still applies there with a constant depending on $V$ and this basis interval. Indeed, the complex-circle estimates evaluate the block probabilities within $O(m^{-1/2})$ of the center, inside $V$ for all sufficiently large $m$, and the finitely many earlier blocks have bounded derivatives. Since $r_i^{-\gamma}=o(a_i)$, we get $R_{n_L}(u)\ge c_\psi a_i A/4$ at some point of each central interval for all sufficiently large $i$. The rest of the lemma applies with $a_i A$ in place of $A$, including the initial witness threshold $L_i a_i A$. The ratio of the two survival probabilities is still at most a constant times $L_i$, since the scaling cancels. More explicitly, if $K_V$ bounds the moment with $1+T$ on $V$, the terminal-path comparison gives $C_\alpha K_V\ge c\,a_i L_i/(1+L_iD_i^{-2\alpha})$. The tree argument forces the moment bound on $V$ to be at least a constant times $a_i D_i^{2\alpha}$, which is impossible.

Finally $p\mapsto\mathbb E_p(1+T)^\alpha$ is lower semicontinuous as the increasing limit of finite tail sums of continuous polynomials. Its finite sublevel sets are closed with empty interior in $[1/3,2/3]$. The Baire category theorem yields the assertion. The residual set may depend on the factory.
\end{proof}

\subsection{A separation by global approximation order at every exponent}
The following gives an independent way of obtaining the two global approximation orders needed for the separation, including integer $\alpha$. Put $E_k(f)=E_k(f;[0,1])$.

\begin{proposition}
For every $\alpha>0$ there are continuous $f_0,f_1:[0,1]\to[1/2,3/4]$ with
\[
 E_k(f_0)\asymp E_k(f_1)\asymp k^{-2\alpha}\qquad(k\ge1),
\]
such that $f_1$ has uniformly bounded $\alpha$-moment and every factory for $f_0$ has infinite $\alpha$-moment at $1/2$. One may also arrange $E_k(f_0)\le E_k(f_1)$ for all $k\ge0$.
\end{proposition}
\begin{proof}
Put $\beta=2\alpha$, and let $s>\beta$ be integral. We shall use a local lower bound to certify the global order. Suppose $E_k(f)\le Ck^{-\beta}$ and on intervals $I_j=[x_j-2^{-j},x_j+2^{-j}]$ contained in $[1/4,3/4]$ one has $E_{s-1}(f;I_j)\ge c 2^{-\beta j}$ for all large $j$. For dyadic $k$, a best approximant $P_k$ has $\|P_k^{(s)}\|_{[1/4,3/4]}\le C' k^{s-\beta}$. Indeed telescope the $P_k$ at dyadic degrees and use the interior Bernstein derivative inequality on each increment, whose norm is $O(k^{-\beta})$ at the corresponding scale. The derivative inequality follows by iterating the first derivative bound on nested intervals strictly inside $[0,1]$. Apply Taylor's theorem to $P_{2^{j-h}}$ at $x_j$. Its local remainder is bounded by $C''2^{-h(s-\beta)}2^{-\beta j}$. For fixed sufficiently large $h$ this forces $E_{2^{j-h}}(f)\ge(c/2)2^{-\beta j}$. Monotonicity then yields the desired global lower bound.

For $f_0(x)=1/2+c_0(x-1/2)_+^\beta$, with $0<c_0\le1/4$, the local bound follows by rescaling since $t_+^\beta$ is never polynomial on $[-1,1]$. Theorem~\ref{thm:local-moment} rules out finite moment at $1/2$. The upper bound on $E_k$ follows from periodic Jackson approximation after $x=(1+\cos\theta)/2$. The resulting function has a H\"older derivative of order $\lceil\beta\rceil-1$ with exponent $\beta-\lceil\beta\rceil+1$, including exponent one.

For $j$ sufficiently large put $z_j=1/2+2^{-j/2}/4$, $\delta_j=2^{-j/2}/64$, $m_j=j^2 2^j$ and $N_j=4^j$. Test whether the empirical fraction of heads in $m_j$ tosses lies within $\delta_j$ of $z_j$. On passing, take $N_j$ more tosses and accept if their fraction is at least $z_j$. Return zero on either failed test and let $F_j$ be the overall acceptance probability. Set
\[
 f_1(x)=1/2+c_1\sum_{j\ge j_0}2^{-\beta j} F_j(x)
\]
with $c_1>0$ small enough that the weights sum to at most $1/4$. This mixture uses the remaining mass for immediate decisions. The pilot costs have summable weighted $\alpha$-moments. The intervals of radii $2\delta_j$ about $z_j$ are disjoint. Outside its interval the pilot passes with probability at most $2e^{-2m_j\delta_j^2}=2e^{-j^2/2048}$ by Hoeffding's inequality \cite{Hoeffding}. Thus the weighted second-stage costs sum to a uniform bound. Since $F_j$ has nonnegative Bernstein coefficients bounded by one at degree $m_j+N_j\le2N_j$, the strip and Jackson argument above gives
\[
 E_k(f_1)\le C\sum_{j\ge j_0}2^{-\beta j}\min\{1,(2^j/k)^s\}
 \le C' k^{-\beta}.
\]

On $x=z_j+t2^{-j}$ for fixed $|t|\le1$, the pilot passes with probability tending to one. The binomial central limit theorem gives $F_j(x)\to\Phi(2t)$, where $\Phi$ denotes the standard normal distribution function. Thus $E_{s-1}(F_j;I_j)$ stays bounded below for $x_j=z_j$, since convergence of polynomials of degree at most $s-1$ at $s$ distinct points would give coefficient convergence and $\Phi(2t)$ is not polynomial. All other terms together have uniformly bounded $s$th derivative on $I_j$. Indeed, for $\ell\ne j$ the distance from $I_j$ to $z_\ell$ is at least $2\delta_\ell+c\,2^{-\ell/2}$ for some fixed $c>0$ once $j_0$ is large. On the complex circle of radius $2^{-\ell}$ about any $x\in I_j$, the normalized real argument $|z|/(|z|+|1-z|)$ is still outside the pilot interval of radius $2\delta_\ell$. The complex-circle estimate therefore gives $|F_\ell(z)|\le C e^{-\ell^2/2048}$. Cauchy's estimate gives a summable derivative bound $C_s2^{s\ell} e^{-\ell^2/2048}$, also valid at all lower orders after increasing $C_s$. The remaining terms therefore contribute local error only $O(2^{-sj})$. This proves the asserted local lower bound and hence the global order for $f_1$. Finally $f_1$ is not polynomial, so all its errors are positive. Decrease $c_0$ to obtain the pointwise ordering of the two error sequences.
\end{proof}

\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with mathematical development, writing and review. The text is primarily AI-generated. The author has checked and understood the statements and results. Independent review of the proofs is pending.

\end{document}